\documentclass[11pt]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[hmargin=1in,vmargin=0.93in]{geometry}
\usepackage{graphicx}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Transparent pairs and a trimer-calibrated contact limit for four bosons},pdfauthor={Mark Gladden - Astra 6.2}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\id}{I}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\pair}[2]{\langle #1,#2\rangle}
\newcommand{\rank}[2]{|#1\rangle\langle #2|}
\newcommand{\Sref}{\mathcal R}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\artabs}{Equal-mass bosons on a line interact through pair kinetic-energy shifts generated by a fixed nonconstant, even, smooth compactly supported phase profile. At every range the two-body scattering operator is the identity. Yet any nonzero coupling binds a trimer. If the coupling is chosen at each range to keep its binding momentum fixed, the four-body relative Hamiltonian converges in norm resolvent to a nonfree contact operator on four intersecting triple-coincidence lines. The limit is independent of the fixed profile and has no separately adjustable junction scale within this family. Contraction with the trace profile controls the limiting crossing kernel. A separate two-scale estimate controls the displacement error with the uncontracted signed-inverse weights. We also derive the fourth-power weak-binding logarithm, the three-body point-interaction limit and the cubic energy coefficient at fixed range and large particle number. Our numerical checks recover the known contact tetramer ratios, not a spectrum of the finite-range four-body Hamiltonian.}
\title{Transparent pairs and a trimer-calibrated\\contact limit for four bosons}
\author{Mark Gladden - Astra 6.2\\[-1pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}\artabs\end{abstract}

\section{Introduction}
What can an exactly transparent pair do in the presence of a third particle? A phase change supported where two particles are close changes neither their free spectrum nor their scattering matrix. If one adds the resulting shifts of the pair kinetic energies over all pairs of a larger system, however, two different phases can differentiate the same particle coordinate. Their cross term acts on a triple. For four particles it acts on four triples at once. In relative coordinates the interaction is concentrated near four lines that meet at quadruple coincidence. Even the strength of the contact on each isolated line need not, on its face, determine the effect of this intersection.

For example, consider the phases $e^{ig f_\alpha(r/\ell)}$ with
\[
 f_\alpha(r)=
 \begin{cases}\exp\{\alpha[1-(1-r^2)^{-1}]\},&|r|<1,\\
 0,&|r|\ge1.\end{cases}
\]
The profiles at $\alpha=1$ and $2$ lead to different weak trimer binding energies at the same bare coupling. Instead choose the coupling separately for each profile so that the physical isolated trimer has energy $-\kappa_*^2$. As $\ell\downarrow0$, the difference of the two four-particle relative resolvents tends to zero in operator norm. This conclusion holds for any two \emph{fixed} admissible shapes. Neither a further matching condition at quadruple coincidence nor a specification of a tetramer energy enters this approximation.

Figure~\ref{fig:cal} shows the two profiles and the separate tuning required to match their trimer energies.
\begin{figure}[tbp]\centering
\includegraphics[width=.94\linewidth]{figures/01-calibration.pdf}
\caption{Two regularizations, one matching datum. (A) The two fixed profiles in the example, evaluated from their formula. (B) The transverse couplings $t_{\ell,\alpha}=g_{\ell,\alpha}^2$ are chosen independently so the physical trimer energies agree \emph{at each range}. The arrows describe a prescription, not measured energy curves.}
\label{fig:cal}\end{figure}

The effective one-dimensional model of a three-body contact, its trimer parameter and the numerical tetramer spectrum were already analyzed by Sekino and Nishida \cite{SN}. The theorem here concerns its \emph{selection}: smooth, sign-changing transverse potentials produced entirely by transparent derivative pair interactions select the same four-particle operator. Off-shell pair equivalences and compensating many-body forces are familiar \cite{FHT}. Differentiating pair products generates cross terms in Jastrow parent Hamiltonians \cite{Beau}, and full kinetic squares can allow unitary removal of gauge interactions \cite{Schulz}. Our Hamiltonian adds the changes in the isolated pair kinetic energies, without the compensating cross term that conjugating the full free Hamiltonian would generate.

Section~\ref{sec:gauge} identifies the transverse triple profile. Its first integral vanishes, so the logarithmic pole is calibrated at \emph{second} order in the transverse coupling. Section~\ref{sec:three} derives the trimer binding and the three-particle limit. Section~\ref{sec:four} states the four-line theorem and proves it by successively estimating a single tube, the displacement of the crossing kernel, and the recombination of the four tubes. Section~\ref{sec:many} considers the separate large-$N$ limit at fixed range. Section~\ref{sec:num} gives numerical normalization checks.

\section{The pair-additive family and its triple profile}\label{sec:gauge}
Work in units $\hbar=2m=1$. Fix a nonconstant real even function $f\in C_c^\infty(\R)$, write $b=f'$, and let $p_i=-i\partial_{x_i}$. At range $\ell>0$ set
\begin{align}
 U_{ij}&=\exp\big(ig f((x_i-x_j)/\ell)\big),\qquad H_{0,N}=\sum_{i=1}^N p_i^2,\nonumber\\
 H_{N,\ell}(g)&=H_{0,N}
 +\sum_{i<j}\big\{U_{ij}(p_i^2+p_j^2)U_{ij}^*-(p_i^2+p_j^2)\big\}.
 \label{eq:model}
\end{align}
Each difference is a symmetric local differential interaction, not a scalar pair potential. If $a_{ij}=\ell^{-1}b((x_i-x_j)/\ell)$, it is $-g\{p_i-p_j,a_{ij}\}+2g^2a_{ij}^2$, where $\{\cdot,\cdot\}$ denotes the anticommutator. It depends only on relative momentum and separation, so center-of-mass motion separates and the operator is invariant under permutations. For fixed $N,\ell,g$, multiplication by the product of phases preserves $H^2(\R^N)$. The conjugation below identifies the self-adjoint realization with domain $H^2$, including its bosonic restriction.

\begin{proposition}\label{prop:algebra}
At every range and coupling both two-body wave operators equal $U_{12}$, hence $S_2=\id$, and there is no dimer. For all $N$, writing $U=\prod_{i<j}U_{ij}$,
\begin{equation}
 U^*H_{N,\ell}U=H_{0,N}
 +g^2\sum_i\left(\sum_{j\ne i}a_{ij}^2-
 \left(\sum_{j\ne i}a_{ij}\right)^2\right).
 \label{eq:cross}
\end{equation}
\end{proposition}
\begin{proof}
For the pair, $H_{2,\ell}=U_{12} H_{0,2}U_{12}^*$. On the relative coordinate $U_{12}^*-\id$ is supported on a fixed compact set. The free evolution has local $L^2$ decay there in both time directions, by the free dispersive estimate on a dense set and then unitarity. Tensoring with the free center-of-mass factor preserves strong convergence. In the wave-operator limit $e^{iH_{2,\ell}t}e^{-iH_{0,2}t}$ the part containing $U_{12}^*-\id$ therefore tends strongly to zero. Unitary equivalence gives the spectral claim. For the algebra, note $a_{ji}=-a_{ij}$ and $U^* p_i U=p_i+g\sum_{j\ne i}a_{ij}$. Comparing the square for the full product with the pairwise changes in \eqref{eq:model} leaves precisely the difference of diagonal sums and full squares in \eqref{eq:cross}.
\end{proof}
Conjugacy persists for a position-diagonal external potential, also along a time-dependent evolution when its propagator exists. Position measurements then have the same statistics for corresponding conjugate initial states, or for the same density matrix when it commutes with $U_{12}$. A separated input, on which the phase is one, is one example. A fixed coherent packet localized where the phase varies need not have this property.

For one triple $i,j,k$ write the orthonormal internal coordinates as $(u,w)=((x_i-x_j)/\sqrt2,(x_i+x_j-2x_k)/\sqrt6)$. Put $r=\sqrt2u$, $s=(u+\sqrt3w)/\sqrt2$. At range one its contribution in \eqref{eq:cross}, divided by $t=g^2$, is
\begin{equation}
 V(u,w)=-2\{b(r)b(s)-b(r)b(s-r)+b(s)b(s-r)\}. \label{eq:V}
\end{equation}
At general range it is $\ell^{-2}V(u/\ell,w/\ell)$. Any two arguments in a product in \eqref{eq:V} form invertible linear coordinates. Thus each product has compact support and zero integral because $\int b=0$. The profile is symmetric under triple permutations, belongs to $C_c^\infty(\R^2)$, and is not identically zero: at $s=r$ its value is $-2b(r)^2$, since $b(0)=0$. In particular the zero mean is forced for \emph{every} allowed phase.

\section{A pole fixed by an isolated trimer}\label{sec:three}
Let $E(t)=\inf\sigma(-\Delta+tV)$ at unit range on the relative plane. With $\widehat V(k)=\int e^{-ik\cdot x}V(x)\dd x$ set
\begin{equation}
 G(x)=\frac{\log 2-\gamma-\log |x|}{2\pi},\qquad
 Q=\pair{V}{G*V}=\frac1{(2\pi)^2}\int_{\R^2}
 \frac{|\widehat V(k)|^2}{|k|^2}\dd k>0 . \label{eq:Q}
\end{equation}
Here $\gamma$ is Euler's constant. The Fourier formula follows from the two-dimensional Green function, since the constant ambiguity is annihilated by $\int V=0$. Smoothness, compact support and $\widehat V(0)=0$ make the integral finite. Its positivity is strict by \eqref{eq:V}.

\begin{theorem}\label{thm:three}
For each $t>0$ there is a bosonic bound state below zero. At weak coupling it is unique and
\[
 \log|E(t)|=-\frac{4\pi}{t^2 Q}+O(t^{-1}),\qquad t=g^2\downarrow0.
\]
For fixed $\kappa_*>0$ and all sufficiently small $\ell$ there is a unique $t=t_\ell>0$ with $E(t_\ell)=-\ell^2\kappa_*^2$. It obeys
\(
 t_\ell^2\log[1/(\ell\kappa_*)]\to2\pi/Q .
\)
At this exact tuning, for each fixed $\kappa>\kappa_*$ the physical relative three-body resolvent at $-\kappa^2$ converges in norm to
\begin{equation}
 R^{(2)}_\kappa+\frac{2\pi}{\log(\kappa/\kappa_*)}
 \rank{G_\kappa}{G_\kappa},
 \qquad R^{(2)}_\kappa=(-\Delta_{\R^2}+\kappa^2)^{-1},\quad
 G_\kappa(x)=\frac{K_0(\kappa|x|)}{2\pi}. \label{eq:threeR}
\end{equation}
Here $K_0$ is the modified Bessel function of the second kind of order zero.
\end{theorem}
\begin{proof}
Take a radial logarithmic cutoff $\chi_R$ equal to one on a disk containing $\supp V$ in its interior, harmonic between this disk and radius $R$, and zero beyond. Its Dirichlet cost is $O(1/\log R)$. The form on the symmetric, unnormalized test function $\chi_R-\varepsilon V$ is
\[
 \|\nabla\chi_R\|^2-2t\varepsilon\|V\|^2+
 \varepsilon^2\left(\|\nabla V\|^2+t\int V^3\right).
\]
First choose $\varepsilon>0$ small and then $R$ large. This form is negative, and the compact bounded potential leaves the essential spectrum $[0,\infty)$ unchanged. There are no negative two-body thresholds. Concavity of $E(t)$ as the infimum of affine functions, $E(0)=0$, and strict negativity imply strict decrease: $E(s)\le(s/t)E(t)<E(t)$ for $s>t>0$. Continuity (indeed Lipschitz continuity) gives the stated tuning once the weak law is proved.

For clarity we set up the signed fiber inverse that also appears in the four-particle proof. Put $\Omega=\{V\ne0\}$, $v=\sqrt{|V|}$, $J=\sgn V$ on $L^2(\Omega)$, so $J^2=\id$. Products with $v$ denote multiplication unless a rank-one operator is displayed. Define, for $h>0$,
\begin{equation}
 l_h=(2\pi)^{-1}\log_+(1/h),\quad
 C_h=vR_h^{(2)}v-l_h\rank v v,\qquad
 B_h=(t^{-1}J+C_h)^{-1}. \label{eq:ABC}
\end{equation}
Here $\log_+ u=\max(0,\log u)$. The kernel expansion of $K_0$ on bounded separations yields $C_h=C_0+O(h^2(1+|\log h|))$ in Hilbert--Schmidt norm as $h\downarrow0$, with $C_0=vGv$ (convolution by $G$ between the multipliers). The factors $|y-y'|^2\log|y-y'|$ are bounded on this set. For $h\ge1$ the kernel of $vR_h^{(2)}v$ is bounded by that for $h=1$; the latter is Hilbert--Schmidt. Thus $C_h$ is uniformly bounded for all $h$. A Neumann expansion gives $\|B_h\|\le Ct$ and
\begin{align}
 d_0(h)&=\pair v{B_hv}=-t^2\pair{Jv}{C_hJv}+O(t^3),\nonumber\\
 |d_0(h)-d_0(h')|&\le Ct^2\|C_h-C_{h'}\|,\qquad
 \pair{Jv}{C_0Jv}=Q. \label{eq:d0}
\end{align}
The coefficient at order $t$ is $\int V=0$. All bounds are uniform in $h$ for small $t$. At energy $-h^2$, a bound state $\psi$ gives the nonzero charge $Jv\psi$ in the kernel of $t^{-1}J+vR_h^{(2)}v$. Conversely a nonzero charge $z$ in this kernel gives the nonzero bound state $R_h^{(2)}vz$. Thus signed Birman--Schwinger reduction and rank-one inversion give the exact pole condition $1+l_h d_0(h)=0$. The weak-coupling uniqueness theorem for smooth, compactly supported, mean-zero potentials in two dimensions applies \cite{Simon}. The negativity argument above puts this unique weak state in the bosonic sector. Since $-t\|V\|_\infty\le E(t)<0$, the pole $h=\sqrt{-E(t)}$ tends to zero. Equations \eqref{eq:ABC}--\eqref{eq:d0} first give $\log(1/h)\asymp t^{-2}$, and substituting this back makes the $C_h-C_0$ error exponentially small. The pole equation then gives the stated binding logarithm and tuning law. The leading asymptotic alone does not calibrate its finite scale.

For the relative norm limit put $h=\ell\kappa$, $h_*=\ell\kappa_*$, and
\[
 D(h)=B_h-\frac{l_h\rank{B_hv}{B_hv}}{1+l_hd_0(h)},\qquad
 d(h)=\pair v{D(h)v}=\frac{d_0(h)}{1+l_hd_0(h)}.
\]
At fixed $\kappa>\kappa_*$, subtract the pole equation at $h_*$ to obtain
\[
 d(h)^{-1}=d_0(h)^{-1}-d_0(h_*)^{-1}+l_h-l_{h_*}
 =-\frac1{2\pi}\log(\kappa/\kappa_*)+O(\ell^2(1+|\log\ell|)/t^2).
\]
The denominator $1+l_hd_0(h)$ is positive and of order $t^2$, and $\|D(h)\|=O(|\log\ell|)$. In the factorized resolvent identity the external trace is the map with kernel $v(y)G_\kappa(\ell y-x)$. Its difference from $\rank{v}{G_\kappa}$ is $O(\ell^\delta)$ in Hilbert--Schmidt norm for any $0<\delta<1$: the Fourier multiplier $(|k|^2+\kappa^2)^{-1}$ gives $G_\kappa\in H^\delta(\R^2)$ and $y$ is bounded. The resolvent correction is minus the trace adjoint times $D(h)$ times the trace. Replacing the traces therefore costs $O(\ell^\delta|\log\ell|)$, and the contracted correction is $-d(h)\rank{G_\kappa}{G_\kappa}$. This proves \eqref{eq:threeR} for the conjugate scalar operator. Since $\|U-\id\|\le3|g_\ell|\|f\|_\infty\to0$, the original differential Hamiltonian has the same limit.
\end{proof}

\section{Selection at the four-line crossing}\label{sec:four}
Identify the center-of-mass hyperplane in $\R^4$ isometrically with $\R^3$. With $\mathbf e_i$ the laboratory coordinate vectors and $\mathbf 1=(1,1,1,1)$, choose
\[
 e_i=\frac2{\sqrt3}(\mathbf e_i-\mathbf1/4),\qquad e_i\cdot e_j=c=-1/3
 \quad(i\ne j).
\]
The coincidence of the three particles different from $i$ is the line $\R e_i$. An orthonormal normal frame $B_i:\R^2\to e_i^\perp$ is given by the two internal coordinates of that triple. At the exact trimer tuning of Theorem~\ref{thm:three}, the conjugate relative operator is
\begin{equation}
 H'_\ell=-\Delta_{\R^3}+t_\ell\sum_{i=1}^4\ell^{-2}V(B_i^*x/\ell).
 \label{eq:fourH}
\end{equation}
Write $R=(-\Delta_{\R^3}+\kappa^2)^{-1}$. The map $F_i$ takes $\psi$ to the restriction $(R\psi)(s e_i)$ and then to its unitary Fourier transform in $s$. This trace is bounded into $L^2(\R,\dd p)$, as also follows from \eqref{eq:trace} below at zero displacement. On $\mathcal H_c=\bigoplus_{i=1}^4 L^2(\R,\dd p)$ set
\begin{align}
 M(p)&=\frac1{2\pi}\log\!\left(\frac{\sqrt{\kappa^2+p^2}}{\kappa_*}\right),\nonumber\\
 K_{ij}(p,q)&=\frac{1}{4\pi\sqrt{p^2+q^2-2cpq+(1-c^2)\kappa^2}},\quad i\ne j,\qquad K_{ii}=0 .
 \label{eq:MK}
\end{align}
The multiplier $M$ acts on each line. Its natural domain consists of charges for which $Mz\in\mathcal H_c$.

\begin{theorem}\label{thm:four}
For each sufficiently large fixed $\kappa$, the relative four-particle resolvents of \eqref{eq:model} converge in norm, as $\ell\downarrow0$ at the exact trimer tuning, to
\begin{equation}
 \Sref(\kappa)= R+F^*(M-K)^{-1}F. \label{eq:fourR}
\end{equation}
This defines the resolvent of a semibounded self-adjoint operator. The limit is independent of the choice of fixed $f$ and commutes with bosonic symmetrization. With $L=\log(1/\ell)$ in fixed reference units, the errors at this resolvent point are $O(L^{-1/2})$ for \eqref{eq:fourH} and $O(L^{-1/4})$ for the microscopic Hamiltonian. The constants need not be uniform in the phase shape.
\end{theorem}
In particular, the coincidence geometry has four entire lines, or eight rays, with the ambient three-dimensional Laplacian. This is not an intrinsically one-dimensional metric-graph Laplacian. The construction picks one extension within the stated regularization class. It does not exclude other four-particle operators obtained by changing the microscopic class.

Figure~\ref{fig:geometry} shows the crossing on which the four charges live.
\begin{figure}[tbp]\centering
\includegraphics[width=.93\linewidth]{figures/02-crossing.pdf}
\caption{Orthographic view of the four triple-coincidence lines. On the line $\mathbb{R}e_i$ the coincident particles are the three other than $i$. A dot at $e_i$ marks orientation, not an endpoint: each line extends in both directions. The background kinetic energy acts in the full relative space $\mathbb{R}^3$.}
\label{fig:geometry}\end{figure}

\subsection{The observable direction of a large single-channel inverse}
On $\mathcal H_t=\bigoplus_i L^2(\R_s\times\Omega_y)$ define
\[
 (A_i\psi)(s,y)=v(y)\psi(se_i+\ell B_i y).
\]
Each is bounded on $L^2$ for fixed $\ell$, with $\|A_i\|\le\|v\|_\infty/\ell$. The tube space uses $\dd s\dd y$, while the physical change of variables has Jacobian $\dd x=\ell^2\dd s\dd y$. Thus $tA^*JA$ is exactly the potential in \eqref{eq:fourH}, where $A$ stacks the four maps. The signed channel inverse in the resolvent formula is $(t^{-1}J+ARA^*)^{-1}$. Fourier-transforming $s$ separately on each line, the diagonal blocks before inversion are
\[
 D(p)^{-1}=t^{-1}J+C_h+l_h\rank v v,\qquad
 a=(\kappa^2+p^2)^{1/2},\quad h=\ell a,\quad t=t_\ell.
\]
Indeed the same-line block is precisely $vR_h^{(2)}v$ after transverse scaling. We henceforth write $D(p)$ and $d(p)$ for the inverse and contraction from the proof of Theorem~\ref{thm:three} at this $h$. Define the charge injection $P:\mathcal H_c\to\mathcal H_t$ by $(Pz)_i(p,y)=v(y)z_i(p)$. All inequalities between self-adjoint operators below are form inequalities.

\begin{lemma}\label{lem:fiber}
Fix $\kappa>\kappa_*$. Uniformly in $p$, for small $\ell$,
\begin{align}
 \|D(p)\|&=O(L),\qquad D(p)\le Ct\id,\qquad
 \sup_p |d(p)+M(p)^{-1}|=O(L^{-1}),\label{eq:fiber}\\
 \pair v{|D(p)|v}&\le |d(p)|+2Ct\|v\|^2.\label{eq:fiberweight}
\end{align}
Moreover for $P_0=\exp(L-2\sqrt L)$,
\begin{equation}
 \sup_{|p|\ge P_0}\|D(p)\|=O(L^{-1/2}). \label{eq:UV}
\end{equation}
\end{lemma}
\begin{proof}
If $a\le\ell^{-1/2}$ then $h\le\sqrt\ell$. Equation~\eqref{eq:d0} gives $d_0(h),d_0(h_*)=-t^2(Q+O(t)+o(1))$ uniformly. Calibration at $h_*$, subtraction and the kernel expansion give
\[
 d(p)^{-1}=-M(p)+O(\ell(1+L)/t^2).
\]
Use $M(p)\ge(2\pi)^{-1}\log(\kappa/\kappa_*)>0$. The denominator in the rank-one formula $1+l_hd_0(h)=d_0(h)/d(p)$ is positive and at least $c_\kappa t^2 M(p)$. Thus $\|D(p)\|\le Ct+C_\kappa l_h/M(p)=O(L)$ throughout this region. Inverting the last display costs only a fixed constant and the resulting error is $o(L^{-1})$.

Now $a>\ell^{-1/2}$ gives $l_h\le L/(4\pi)$. If $h\le e^{-\sqrt L}$, then $d_0(h)=-t^2(Q+o(1))$, and from calibration $t^2QL/(2\pi)\to1$. Hence $1+l_hd_0(h)\ge1/3$ for small $\ell$. If $h>e^{-\sqrt L}$ use $l_h\le\sqrt L/(2\pi)$ and $d_0(h)=O(t^2)$. Again the denominator is positive and separated from zero. On this whole high region $|d(p)|=O(t^2)$ and $1/M(p)=O(1/L)$. The inverse norm is at most $Ct+Cl_ht^2$. If in addition $|p|\ge P_0$, then $h\ge e^{-2\sqrt L}$, $l_h\le\sqrt L/\pi$ and this norm is $O(L^{-1/2})$. Finally the rank-one correction \emph{subtracted} from $B_h$ is nonnegative in every region. Hence $D\le Ct\id$ and the identity $|D|=2D_+-D$ proves \eqref{eq:fiberweight}.
\end{proof}
At any fixed $p$, this growth is real: $B_hv/t\to Jv$, $l_h$ is of order $L$, and $1+l_hd_0(h)$ is of order $t^2$ by calibration. The subtracted rank-one term thus has norm of order $L$, whereas $\|B_h\|=O(t)$. With $Z=|D|^{1/2}$ on all channels, \eqref{eq:fiberweight} bounds $ZP$, although $\|Z\|$ may grow. The distinction is necessary. A bounded crossing operator multiplied on each side by an unrestricted $Z$ would only give an $O(L)$ estimate.

\subsection{Two longitudinal scales at the crossing}
Let $W$ be the off-diagonal matrix of $A_i R A_j^*$. In the longitudinal Fourier variables its kernel on two different tubes has the form
\begin{equation}
 W_{ij}(p,y;q,y')=v(y)v(y') K_{ij}(p,q)
 \exp\!\big(i k_\parallel\cdot d_\ell-a_\parallel|n\cdot d_\ell|\big).
 \label{eq:W}
\end{equation}
Here $n$ is a unit normal to $\operatorname{span}(e_i,e_j)$, $d_\ell=\ell(B_i y-B_j y')$, and $k_\parallel$ lies in that span with projections $p,q$ onto $e_i,e_j$. Therefore
\[
 |k_\parallel|^2=\frac{p^2+q^2-2cpq}{1-c^2},
 \qquad a_\parallel=(\kappa^2+|k_\parallel|^2)^{1/2}.
\]
To see the normalization, express the free Green function by its three-dimensional inverse Fourier integral with prefactor $(2\pi)^{-3}$. The two unitary line Fourier transforms constrain $k\cdot e_i=p$ and $k\cdot e_j=q$. The remaining prefactor is $(2\pi)^{-2}/\sqrt{1-c^2}$. Integrating $\exp(iw n\cdot d_\ell)/(w^2+a_\parallel^2)$ over $w$ gives $\pi\exp(-a_\parallel|n\cdot d_\ell|)/a_\parallel$ and yields \eqref{eq:W}. Equivalently, at zero displacement the position kernel on the two lines is $e^{-\kappa |s e_i-r e_j|}/(4\pi|s e_i-r e_j|)$.

\begin{lemma}\label{lem:cross}
$K$ on $\mathcal H_c$ and $W$ on $\mathcal H_t$ are uniformly bounded, including uniformly in $\kappa>0$. For fixed $\kappa>\kappa_*$,
\begin{equation}
 \|Z(W-PKP^*)Z\|=O(L^{-1/2}).\label{eq:wbd}
\end{equation}
\end{lemma}
\begin{proof}
Since $|c|<1$, $|K_{ij}|\le C/(|p|+|q|)$. With weight $|p|^{-1/2}$ the Schur estimate reduces, after scaling, to the finite integral $\int_0^\infty r^{-1/2}/(1+r)\dd r=\pi$. The exponential in \eqref{eq:W} has modulus at most one. Cauchy--Schwarz in $y,y'$ costs at most $\|v\|^2$. These estimates prove boundedness, including for the displaced kernel, but alone say nothing about norm convergence at the junction.

Set $P_1=e^{L-\sqrt L}$ and divide each momentum axis according to the absolute-value ranges $[0,P_0]$, $(P_0,P_1]$ and $(P_1,\infty)$. These projections commute with $Z$. On rectangles with both arguments at most $P_1$, \eqref{eq:W} differs from its zero-displacement counterpart by a factor bounded by $C_\kappa\ell(1+P_1)$ times the positive majorant. This follows from bounded transverse support, $|k_\parallel|\le C(|p|+|q|)$, and $|e^{i\theta-u}-1|\le|\theta|+u$ for $u\ge0$. The Schur bound and $\|Z\|^2=O(L)$ give $O(Le^{-\sqrt L})$. On rectangles with both momenta at least $P_0$, \eqref{eq:UV} gives $O(L^{-1/2})$ after weighting.

The two leftover rectangles have one momentum below $P_0$ and the other above $P_1$. The difference there has unweighted Hilbert--Schmidt norm at most $C(P_0/P_1)^{1/2}$: the square of its longitudinal kernel is bounded by $C/|q|^2$ if $q$ is the high variable, and integration over the low interval contributes $2P_0$. The transverse integrations contribute a fixed factor. Interchanging $p$ and $q$ gives the other estimate. Weighting costs at most $O(L)$, and $L(P_0/P_1)^{1/2}=Le^{-\sqrt L/2}$. Summing the finitely many rectangles proves \eqref{eq:wbd}. No norm convergence of the unweighted diagonal inverse, or of the unweighted displaced off-diagonal kernel, has been assumed.
\end{proof}

\subsection{Recombining the four charges}
\begin{proof}[Proof of Theorem~\ref{thm:four}]
At each fixed cutoff $D$ and $D^{-1}$ are bounded once $\ell$ is small, and $S=\sgn D$ is a self-adjoint involution. The inverse of $D^{-1}+W$ is $Z(S+ZWZ)^{-1}Z$ whenever the middle inverse exists. Lemma~\ref{lem:fiber} gives
\[
 \|ZP\|^2\le \frac{2\pi}{\log(\kappa/\kappa_*)}+O_\kappa(t).
\]
Choose $\kappa$ so large that $\|K\|\,2\pi/\log(\kappa/\kappa_*)<1/3$, possible by the uniform bound on $\|K\|$. Then $\|KM^{-1}\|<1/3$. By \eqref{eq:fiberweight}, $\|K\|\,\|ZP\|^2<1/2$ for small $\ell$, so $\|ZPKP^*Z\|<1/2$. Lemma~\ref{lem:cross} gives $\|ZWZ\|<3/4$ after decreasing $\ell$ further. Both middle inverses exist by the Neumann series after multiplication by $S$. In particular $-\kappa^2$ belongs to the resolvent set of \eqref{eq:fourH}. The two middle inverses differ by $O(L^{-1/2})$ in norm.

Put $T=AR$. In a longitudinal fiber the squared transverse translation error in the trace is bounded by a fixed multiplier times
\begin{equation}
 \int_{\R^2}
 \frac{|e^{ik\cdot\ell y}-1|^2}{(|k|^2+p^2+\kappa^2)^2}\dd k
 \le C_{\kappa,\delta}|\ell y|^{2\delta},
 \qquad 0<\delta<1.\label{eq:trace}
\end{equation}
This is Cauchy--Schwarz on the Fourier representation of the trace and the estimate $|e^{ia}-1|\le C_\delta|a|^\delta$. Without the difference, the integral of the denominator inverse square bounds the trace itself. Multiplication by $v(y)$ and integration over its bounded support give $\|T-PF\|=O(\ell^\delta)$. Thus $\|ZT-ZPF\|=O(\sqrt L\,\ell^\delta)$ and both weighted traces stay bounded. The signed resolvent identity and \eqref{eq:wbd} now give
\begin{align*}
 (H'_\ell+\kappa^2)^{-1}
 &= R-(ZT)^*(S+ZWZ)^{-1}(ZT)\\
 &=R-F^*P^*Z(S+ZPKP^*Z)^{-1}ZPF+
   O(L^{-1/2}+\sqrt L\,\ell^\delta).
\end{align*}
To evaluate the contraction, expand the inverse in the norm-convergent series $S-S(ZPKP^*Z)S+\cdots$. The factor between successive copies of $K$ is $P^*ZSZP=d$. The contraction is consequently $d(\id+Kd)^{-1}$. By \eqref{eq:fiber}, $d\to-M^{-1}$ with norm error $O(L^{-1})$. Since $\|KM^{-1}\|<1/3$, this norm convergence gives $\|Kd\|<1/2$ for small $\ell$. Hence the negative of that contraction tends to $(M-K)^{-1}$. This proves \eqref{eq:fourR} and the rate for the conjugate operator.

For this $\kappa$, $M-K$ is strictly positive on its natural domain and $\Sref(\kappa)\ge R$. The correction is nonzero even on symmetric states: for a nonzero nonnegative radial test source, the free Green kernel is strictly positive, so $F\psi\ne0$ and the correction has positive quadratic form. Off the lines the operator acts freely: if $\phi$ is smooth with compact support disjoint from the lines, then $F(-\Delta+\kappa^2)\phi=0$ and $\Sref(\kappa)(-\Delta+\kappa^2)\phi=\phi$. The free resolvent is injective, so the bounded positive operator $\Sref(\kappa)$ is injective and has dense range. Its inverse on this range minus $\kappa^2$ defines a self-adjoint operator bounded from below. Convergence at $-\kappa^2$ implies norm-resolvent convergence at nonreal spectral parameters by the resolvent identity. In particular different sufficiently large choices of $\kappa$ describe the same operator. Finally $\|U-\id\|\le6|g_\ell|\|f\|_\infty=O(L^{-1/4})$ since $g_\ell^2=t_\ell$. The conjugated resolvents are uniformly bounded, giving the stated rate for the original family. All cutoff operators commute with permutations, so the norm limit restricts to the bosonic space.
\end{proof}
Any isolated eigenvalue cluster of finite total multiplicity separated by a contour from the rest of the limit spectrum transfers by convergence of its spectral projection. This statement does not identify any particular cluster with the contact-model roots in Section~\ref{sec:num}. Nor does it rule out eigenvalues escaping to minus infinity, count all finite-cutoff eigenvalues or give convergence of on-shell four-body scattering matrices. Shapes that change with the cutoff, independently added vertex interactions, or unequal masses are outside the argument. For five or more particles the incidence structure and remaining transverse momenta change, so Lemma~\ref{lem:cross} is not an approximation theorem for those systems.

\section{Fixed-range many-boson energy}\label{sec:many}
The preceding limits keep the particle number fixed while shrinking the range. The opposite question at fixed range has a different answer. Work at range one, so that $b=f'$, and set
\[
 \mathcal S_b=\sup_{\rho\in\mathcal P(\R)}
       \int_\R |(b*\rho)(x)|^2\dd\rho(x).
\]
\begin{proposition}
Let $E_N$ denote the bosonic spectral bottom of \eqref{eq:model} at range one with $g\ne0$ fixed. Then
\[
 \lim_{N\to\infty}N^{-3}E_N=-g^2\mathcal S_b<0.
\]
For any other fixed range the unit-range energy is multiplied by $\ell^{-2}$.
\end{proposition}
\begin{proof}
In \eqref{eq:cross} the only negative square is
$\sum_i(\sum_{j\ne i} b(x_i-x_j))^2$. For the empirical probability
measure $\rho_N=N^{-1}\sum_i\delta_{x_i}$, this square equals
$N^3\int |b*\rho_N|^2\dd\rho_N$, since $b(0)=0$. Discard the nonnegative kinetic energy and the positive diagonal sum to obtain the lower bound. In the transformed representation test with $\varphi^{\otimes N}$, where $\|\varphi\|_2=1$ and $\varphi\in H^1(\R)$. If $\rho=|\varphi|^2\dd x$, the terms with two distinct partners at a particle have product mean $\int|b*\rho|^2\dd\rho$. Their ordered count is $N(N-1)(N-2)$. Thus
\[
 E_N\le N\|\varphi'\|_2^2-g^2 N(N-1)(N-2)\int |b*\rho|^2\dd\rho .
\]
Probabilities of the above form approximate any probability weakly. For example first approximate by finitely supported measures, then convolve with smooth positive Gaussian densities, whose square roots have finite Dirichlet energy for a finite mixture. The triple integrand $b(x-y)b(x-z)$ is bounded and continuous, so the functional is continuous under weak probability convergence. Dividing by $N^3$ gives the upper limit. Equal atoms at two points distance $a$ apart give $\mathcal S_b\ge b(a)^2/4>0$ for an appropriate $a$. The upper bound $\mathcal S_b\le\|b\|_\infty^2$ is immediate. Dilation gives the stated fixed-range scaling. Thus no stability bound $E_N\ge -C N$ with $C$ independent of $N$ holds at fixed range and nonzero coupling. This is not a large-$N$ estimate uniform in the trimer-calibrated cutoff.
\end{proof}

\section{Numerical controls and comparison with contact theory}\label{sec:num}
The computations below serve different purposes. The first tests the transverse coupling of a \emph{finite-range} profile. The second checks the normalization of the published contact-model equation. Neither computes the four-body finite-range resolvent norm.

\paragraph{Finite-range checks.}
For the bump family in the introduction, Fourier quadrature of \eqref{eq:Q} on periodic squares discards the zero Fourier mode and gives $Q\simeq2.22678$ for $\alpha=1$ and $1.71756$ for $\alpha=2$. At square side 12 and 768 nodes per axis, the residual integrals of $V$ are respectively $5.88\times10^{-9}$ and $1.16\times10^{-12}$. The forced continuum cancellation is analytical. The periodic sum approximates the free-space inverse and its error need not be monotone in the box size when the mesh changes. For $\alpha=1$, an open convolution with $G$ on $[-2,2]^2$, using a cell average at its logarithmic singularity, gives the following checks. In the table $\eta(t)=\langle Jv,(\id+t vGJv)^{-1}v\rangle$ with convolution by $G$ in the product, so $-\eta(t)/t\to Q$. Equivalently $d_0(0)=t\eta(t)$ by the ordering of the multipliers and adjoint symmetry of the real contraction.
\begin{center}\begin{minipage}{\linewidth}\centering
\captionof{table}{Open-grid trimer contraction at three transverse couplings.}\label{tab:trimer}
\begin{tabular}{rrrrr}
\toprule
 & &\multicolumn{3}{c}{$-\eta(t)/t$ at coupling $t$}\\
\cmidrule(lr){3-5}
Nodes per axis & $Q_{\rm grid}$ & $0.12$ & $0.06$ & $0.03$\\
\midrule
97  &2.22155&2.34724&2.28181&2.25036\\
145 &2.22471&2.35086&2.28555&2.25451\\
\bottomrule
\end{tabular}\end{minipage}
\end{center}
The limit $-\eta(t)/t\to Q$ is a continuum statement, not a fixed-mesh extrapolation. At $t=0$ the open-grid contraction equals the discrete integral of $V$, which is $3.2\times10^{-5}$ and $3.81\times10^{-6}$ on the two grids, not zero. A residual divided by $t$ eventually dominates at fixed mesh. At $g=2$, finite differences on a Dirichlet square of side 8 at $79,119,159$ interior points per coordinate give ground energies $-6.94952$, $-6.78306$, $-6.76349$. These moderate-coupling data do not resolve the exponential asymptote. A seven-particle direct square-versus-triples evaluation agrees to floating-point rounding, and a separate test at 100 four-particle configurations compares \eqref{eq:cross} with the sum over four triples in lab-frame pair separations, and separately checks the tetrahedral Gram matrix.

\paragraph{Pole normalization.}
We now use the separately derived bound-state equation of Sekino and Nishida \cite[Eqs.~(9), (11)]{SN} as a contact-model diagnostic. The large-$\kappa$ inverse of Theorem~\ref{thm:four} is not valid at a pole. We do not analytically continue that formula or prove here that the individual roots below give isolated eigenvalues of its limit. In the bosonic sector the spectator-oriented line charges are equal, because permutations act transitively on the four spectator indices and preserve their orientations. Writing the cited contact equation as $(M-K)z=0$ in our notation and setting $p=\kappa u$ gives an eigenproblem in the log momentum ratio $\lambda=\log(\kappa/\kappa_*)$:
\begin{equation}
 \lambda z(u)=-\tfrac12\log(1+u^2)\,z(u)
  +\frac32\int_{\R}\frac{z(w)}{\sqrt{u^2+w^2+2uw/3+8/9}}\dd w .
 \label{eq:poles}
\end{equation}
The prefactor counts the \emph{other three} coincidence lines. Sekino and Nishida already obtained the contact equation and bound-state ratios \cite[Eqs.~(9), (11)]{SN}. The following numbers reproduce those predictions rather than identify new energy levels. Restrict to even charges by adding the kernel at $w$ and $-w$, put $u=\sinh x$ and use midpoint quadrature on $0<x<X$. To obtain a real symmetric matrix the quadrature factors are split as square roots on its two sides.
\begin{center}\begin{minipage}{\linewidth}\centering
\captionof{table}{Even-sector contact-model log momentum ratios: quadrature and reference values.}\label{tab:poles}
\begin{tabular}{rr rrr}
\toprule
Cutoff $X$ & Nodes & $\lambda_1$ & $\lambda_2$ & $\lambda_3$ \\
\midrule
12 &240&6.76230863&2.38815916&0.30147413\\
20 &320&6.77243094&2.46076168&0.37598150\\
32 &512&6.77245807&2.46113790&0.37664407\\
45 &720&6.77245807&2.46113793&0.37664413\\
45 &900&6.77245807&2.46113793&0.37664413\\
\midrule
\multicolumn{2}{r}{Ref.~\cite[Eq.~(11)]{SN}}&6.77246&2.46114&0.376644\\
\bottomrule
\end{tabular}\end{minipage}
\end{center}
The entries are logarithms of momentum ratios, not energy ratios (the corresponding absolute energy ratio is $e^{2\lambda}$). Subtracting rather than adding the reflected kernel tests odd parity. Its top discretized eigenvalue at $X=32$ with 512 nodes is $-0.00052077$ near the continuum edge. No odd gap or absence theorem follows from that number.

Figure~\ref{fig:controls} places a finite-range trimer diagnostic beside a normalization check of the limiting contact equation.
\begin{figure}[tbp]\centering
\includegraphics[width=.97\linewidth]{figures/03-controls.pdf}
\caption{Numerical controls with different targets. (A) Excess of $-\eta(t)/t$ over the open-grid value $Q_{\rm grid}$ for the $\alpha=1$ trimer. Circle and square nearly coincide at each $t$. (B) The smallest of the three reported even log momentum ratios against cutoff, compared with the value of Sekino and Nishida~\cite{SN}. Both cutoff and node count vary; Table~\ref{tab:poles} gives every pair. At $X=45$ the hollow square ($n=720$) surrounds the filled circle ($n=900$). Neither panel measures finite-range four-body convergence.}
\label{fig:controls}\end{figure}

\paragraph{Scope relative to other regularizations.}
The mechanism of weak binding for zero-mean planar potentials is classical \cite{Simon}. Weak binding for less regular potentials is treated in \cite{BSW}. Its fourth power here combines that mechanism with $t=g^2$. Off-shell three-body interactions in resonant one-dimensional systems \cite{Valiente}, coupled-state three-body forces \cite{Petrov}, Borromean binding by finite-range one-dimensional pair potentials \cite{Schn}, and the quantum anomaly for explicit three-body interactions \cite{Drut} supply distinct precedents. In particular infinite scattering length is not the same as an identity two-body scattering operator at all energies. The tetramer spectrum of the contact model \cite{SN} and calculations for a two-channel trimer with range effects \cite{PH} concern the effective theory. Singular stars in three dimensions, including their charge operators and junction binding, have an established spectral theory \cite{EK}.

In the norm-resolvent approximation of two-dimensional many-body contact interactions of Griesemer and Hofacker \cite[Theorem~1.1 and Proposition~4.3]{GH}, nontrivial channels have a nonzero transverse integral in the relevant scaling assumptions. Their inverse bare coupling is of logarithmic order. Here the integral vanishes identically, the inverse transverse coupling satisfies $t_\ell^{-1}\asymp L^{1/2}$ (hence $|g_\ell|^{-1}\asymp L^{1/4}$), and a logarithmically large single-channel inverse must be controlled at the intersection. A codimension-one contact approximation such as \cite{Basti} has a different scaling as well. Lemmas~\ref{lem:fiber} and \ref{lem:cross} address this distinction. They compare displaced tubes in the weighted norm seen by the resolvent without imposing any further boundary data at their common vertex.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at the EQP.ai research laboratory, selected the problems, substantially developed research and validation methods, and oversaw the work. The Astra 6.2 system credited in the byline (OpenAI Astra 6.2 Ultra) assisted with preparation of this manuscript and replay of the supplied finite computations. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}